\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={One nonlocal game predicate and three dyadic coin biases},
 pdfauthor={Mack Grenfell},
 pdfsubject={Finite-dimensional tensor strategies. Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 pdfkeywords={nonlocal games, left-c.e. reals, Bell inequalities, OpenAI Codex},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3ex plus -1ex minus -.2ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries\color{coal}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.4ex plus -.5ex minus -.2ex}{.9ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\F}[1]{\lVert #1\rVert_{\mathrm F}}
\newcommand{\op}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\st}[1]{\lVert #1\rVert_D}
\newcommand{\ph}{\varphi}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\val}{\omega^*}
\newcommand{\cA}{\mathcal A}
\newcommand{\cV}{\mathcal V}
\newcommand{\cL}{\mathcal L}
\newcommand{\LC}{\mathrm{LC}}
\newcommand{\ZZ}{\mathbb Z}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23.5}{27}\selectfont\bfseries One nonlocal game predicate\\and three dyadic coin biases\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Fix one finite question set and one symmetric Boolean winning rule
with binary answers. We show that they can be chosen so that varying only
three dyadic coin biases in a fixed question sampler realizes every
left-c.e.\ real in $[0,1]$ as a finite-dimensional entangled value.
The two players receive independent samples from the same law.
Earlier work establishes the spectrum with the game table allowed to
vary. Here the table stays fixed across all target values. For $d\ge3$
biases and targets in a fixed compact interior interval, an $n$-bit
program approximating the target from below gives a list of at most
$2^{2n/(d-2)+O(\log(n+2))}$ candidate bias vectors, one exact. Any
indexed candidate can be computed in polynomial time.\par
\endgroup

\section{A fixed question set and winning rule}\label{sec:intro}

A game has two players, one round, finite question and answer sets,
a rational distribution on question pairs and a Boolean predicate $V$.
The players receive their own questions and cannot communicate.
Write $\val(G)$ for the supremum of the winning probability over all
finite-dimensional tensor product strategies. Thus the conditional laws are
\[
 p(a,b\mid x,y)=\langle\psi,(P_{xa}\otimes Q_{yb})\psi\rangle ,
\]
where $\psi$ is a unit vector and each local measurement is a list of
positive operators summing to the identity. There is no dimension bound.
Let $\LC$ denote the left computably enumerable reals, limits of computable
nondecreasing rational sequences. A program giving such a sequence is a
\emph{lower name}.

\begin{theorem}\label{thm:main}
There are a single finite set $X$, a Boolean predicate $V$ on
$X^2\times\{0,1\}^2$ satisfying
$V(x,y,a,b)=V(y,x,b,a)$, and a fixed sampler with output law $\mu_t$ on $X$
such that
\[
 \big\{\val(V,\mu_t\otimes\mu_t):t\in([0,1]\cap\ZZ[1/2])^3\big\}
       =\LC\cap[0,1].
\]
The sampler uses fixed finite numbers of fair tosses and independent
tosses of coins with biases $t_1,t_2,t_3$. Every interior value has a
realization with full support. The endpoints allow degenerate laws.
Each value can be approached on maximally entangled states by real
projective measurements giving equal answers to equal questions.
\end{theorem}

The order of quantifiers matters. The earlier manuscript
\cite[Theorem~1.1]{values} gives the left-c.e.\ spectrum with
independent uniform questions and symmetric binary rules. Its
construction chooses the game table for each target and can impose an
equality test on the diagonal for positive targets. Here $X,V$ and the
sampler are chosen once. The three biases specify the target. Agreement
on equal questions describes our approaching strategies, with no
diagonal condition on the predicate.

\begin{corollary}\label{cor:uniform}
The same spectrum holds with independent uniform bit strings of equal
length as questions and symmetric binary predicates, allowing the length
and predicate to vary. It is unchanged by taking the closure of the
finite-dimensional correlations.
\end{corollary}
\begin{proof}
A dyadic law gives a partition of the strings into cells of the prescribed
relative sizes. Apply the predicate to cell names. Strategies on names
lift, and averaging each player's measurements within each nonempty cell
recovers the score of any strategy on strings, by independence. The
closure statement follows from continuity of the linear score.
\end{proof}

\topic{The easy inclusion}
As in Goldbring \cite[\S2, p.~7]{gold}, finite-dimensional scores
can be approximated from below uniformly in the game. For example,
use local projective measurements on enlarged spaces. Indeed
$\xi\mapsto\sum_a\sqrt{P_{xa}}\xi\otimes e_a$ is an isometry for each
$x$, hence is the restriction of a unitary to a common input copy.
Pulling back the coordinate projections by these unitaries gives the
required simultaneous dilation. Enumerate dimensions, outcome ranks,
normalized nonzero rational complex vectors and bases obtained by
Gram--Schmidt from nonsingular rational complex matrices. They give dense
choices of states and projective measurements. Their scores are computable
and dovetailing lower approximations gives the assertion. This also works
for rational signed scores, called Bell functionals below.

\topic{A finite list}
An exact choice of biases can use finitely many initial digits of the
target. The next result bounds how many. Fix a universal binary
programming language for lower names, with length measured in bits.
All logarithms below have base two.

\begin{theorem}\label{thm:list}
For each fixed $d\ge3$ there is a version of Theorem~\ref{thm:main}
with $d$ dyadic biases. Fix rational $0<\eta<1/2$. There is a
computable integer length
\[
 R(n)=2n/(d-2)+O_{d,\eta}(\log(n+2))
\]
and a polynomial-time algorithm taking an $n$-bit lower name of
$\alpha\in[\eta,1-\eta]$ and an $R(n)$-bit index to a dyadic
parameter vector. At index $\lfloor 2^{R(n)}\alpha\rfloor$ the
resulting game has value exactly $\alpha$. Thus a list of at most
$2^{R(n)}$ candidates suffices. The predicate and sampler for $d$
work for all such intervals.
\end{theorem}

At $d=3$ the index needs $2n+O_\eta(\log(n+2))$ bits. The coefficient
of $n$ can be made arbitrarily small by increasing the fixed number of
biases. The algorithm can print each candidate without executing the
lower name. It need not recognize which index works.

The obstruction to a uniform exact choice for free games with bounded
answers is treated in \cite[Theorem~11.1 and Corollary~11.2]{values}.
For a fixed finite format there is a short argument that no algorithm
always selects one correct game even for a promise of two distinct
rational targets.
The value as a function of the bounded coefficient table is
$1$-Lipschitz in $\ell^1$. At one fixed tolerance smaller than a quarter
of the separation, a sufficiently fine finite rational net with rational
approximations to its values can be hardwired into a program. Its
existence suffices. Applying it after the proposed algorithm would decide
halting, by starting at the lower target and rising to the higher one on
halting. Even allowing arbitrary formats, a single exact algorithm on all
of $[0,1]$ would decide halting by distinguishing zero from one. Positivity
is decidable by looking for a supported question pair with a winning
answer pair, since a deterministic strategy can realize that event.

\subsection{Earlier constructions and the gap input}

The method of \cite[\S\S7--9]{values} already rewards permitted digit
prefixes and bounds excess reward by squared errors in operator tests.
Its Bell construction allows the number of questions to grow with the
prefix, and its final calibration enlarges the question set. To keep
the format fixed we put both a program and a coarse value into the
biases. Two streams have a prescribed sum but still carry program bits.
The program length does not affect the number of tests or the penalty
coefficient. For each fixed sequence of slice choices the bound for
a forbidden prefix costs a polynomial in the prefix length. A second
discounted equation cancels the first-order error in the score.

Duman \cite[Theorem~1]{duman} classifies triples of optima for a rational
linear objective on a fixed face of synchronous correlations. An exact
equality is imposed separately in each model. The finite and closure
optima there can differ. Subtracting a finite multiple of the exposing
functional preserves the value of any point on the face, including a
closure point, and so cannot generally recover the constrained finite
supremum. Here the score must bound every strategy, including those which
fail the intended equations by arbitrarily small amounts.

We use the following external theorem of Fu, Yu, Zhang and Zhao
\cite[Theorem~4, \S4.1 and Corollary~17]{fu}. For a fixed semidecision
procedure and an input word $w$, one can produce in deterministic
polynomial time a nonempty explicit list of triples of distinct variable
indices with signs $b\in\{-1,1\}$.
\begin{itemize}
\item On acceptance there are reflections (self-adjoint unitaries) in a
common nonzero finite dimension commuting within each triple, with
product $bI$ there.
\item Otherwise the following game has value at most $1-g$ for an absolute
$g>0$. Choose a uniform row occurrence and a uniform position in it.
Alice sees the row and returns three signs of product $b$. Bob sees only
the selected variable and must match her sign in that position.
\end{itemize}
A semidecider here halts exactly on acceptance. It is the time to
\emph{print the list} that is polynomial. An accepting computation may
take arbitrarily long. We use the base gap only. The distinction between
this gap and the repetition count in the numerical version is discussed
in \cite[pp.~47--49]{fu}. All existence and algorithm statements below
allow fixed integer bounds, including an upper bound on $1/g$. We give
no numerical instantiation of the resulting finite table.

\topic{Plan}
Section~\ref{sec:prefix} tests a proposed word using the list above.
Sections~\ref{sec:clock} and~\ref{sec:score} turn the word test into
a discounted sum with a quadratic error bound. Section~\ref{sec:bell}
turns this bound into an ordinary binary Bell functional.
Section~\ref{sec:encode} programs it by a few scalars.
Sections~\ref{sec:table} and~\ref{sec:coins} put the scalars into a
question law and recover the exact target. Every auxiliary matrix in
the proof disappears before the final game is defined.

\section{Testing a single prefix}\label{sec:prefix}

A projective measurement (PVM) is a list of orthogonal projections summing
to $I$. For now our variables are PVMs, individual projections and
unitaries on one finite-dimensional space. Write $\re X=(X+X^*)/2$.
An equation means a residual
$R=0$ with $R$ a noncommutative polynomial with real rational coefficients
in these matrices and their adjoints. For $D\ge0$ with $\F D=1$, put
\begin{equation}\label{eq:error}
 \ph(X)=\tr(D^2X),\qquad \st X=\F{XD},\qquad
 \delta^2=\sum_R\st R^2+\sum_G\F{[D,G]}^2 .
\end{equation}
The Frobenius norm uses unnormalized trace. The second sum runs over all
primitive matrices, including measurement outcomes. Enlarging the finite
list always enlarges the error budget. In a tracial assignment of dimension
$r$ we take $D=I/\sqrt r$. Constants in norm estimates are independent
of $r$ and of the spectrum of $D$.

For contractions $A,B,L,Q$ we have
\begin{equation}\label{eq:context}
 \st{L(A-B)Q}\le\st{A-B}+2\F{[Q,D]} .
\end{equation}
Indeed move $D$ past $Q$. A word of length $s$ in fixed contractions
with commutator errors $O(\delta)$ has commutator error $O(s\delta)$ by
telescoping. For fixed bounded polynomials the same substitution rule
holds with fixed factors. Taking adjoints costs at most the commutator
error since $\F{X^*D}=\F{DX}$.

Let $\Sigma$ be a fixed finite alphabet. A projection $O$ marks the
active space and $Z$ the initial space. For each letter $a$ there are
finitely many steps $K_{ja}$, contractions given by fixed words, with
$K_{ja}O=K_{ja}$ identically. Include
\[
             (I-O)Z=0,\qquad (I-O)K_{ja}=0 .
\]
We shall use steps which are partial isometries. For
$w=a_1\cdots a_n$ and a fixed sequence of indices write
$S_n=K_{j_na_n}\cdots K_{j_1a_1}Z$.

\begin{lemma}[Prefix test]\label{lem:prefix}
For any computably enumerable language $\cL\subseteq\Sigma^*$ containing
the empty word there is a fixed finite extension by variables and equations
and a polynomial $p$ such that
\begin{equation}\label{eq:bad}
                 w\notin\cL\quad\Longrightarrow\quad
                 \st{S_n}\le p(n)\delta .
\end{equation}
For the converse construction, suppose the active space consists of
levels of a finite path starting at $Z$, one letter per level. The steps
for that letter take disjoint slices partitioning the level isometrically
onto the next level, one slice for each index. The last slices go to unused
space. If all level prefixes belong to $\cL$, the extra workspace including
each level costs at most $v(n)$ times its dimension at depth $n$, for a
fixed polynomial $v$, after a common multiplicity enlargement. Equations
hold except for errors supported at the final transition.
\end{lemma}

\subsection{A finite set of commands}

For a related instruction reader see Duman \cite[Lemma~3]{duman}. We prove Lemma~\ref{lem:prefix} in stages. For a list with $r$ variables
we use just three unitary generators $G_1,G_2,G_3$. Define words
\[
 B_i=G_1^{-(i-1)}G_2G_1^{i-1},\qquad
 W_i=B_iG_3B_i^*G_3^*,\qquad
 w_i=\prod_{a=0}^{r-1}G_1^a W_iG_1^{-a}.
\]
Given any reflections $T_i$, take $r$ cyclic slots, each consisting of
two copies of their space. Let $G_1$ shift the slots forward, $G_2$
act as $\operatorname{diag}(T_i,I)$ in slot $i$, and $G_3$ interchange
the two copies in slot one only. Then $W_i$ is identity except in slot
one where it is $\operatorname{diag}(T_i,T_i)$. Thus $w_i$ repeats
$T_i$ throughout. For arbitrary generators the words are still unitaries.

Print tests $w_i^2=I$ and, for each row, tests of all six ordered
products against $bI$. Each test begins with a reset of a unitary
accumulator, then left multiplications by generators or inverses in
reverse word order, then a sign check. Idle steps are allowed. A
deterministic tape machine on the reversed input $a_n\cdots a_1$ can
produce this schedule in polynomial time. It reverses the input, runs
the fixed list reduction, numbers the variables and expands these
polynomial-length words. In particular it does not run the semidecider.
It can store the schedule on a separate track
and return to the leftmost cell, called home, for every command. Multiple
tracks and head positions can be simulated by a single head scanning the
used interval once in each direction per step, at polynomial cost.
Command states occur at home. The machine starts in a fresh state and
halts at home after at least one step.

\subsection{Two copies of the tape}

Let $U,V,U',V'$ be time and space shifts for two copies. Impose pairwise
commutation of these unitaries. A PVM $(X_s)$ records a cell symbol,
including a head state when present, a home flag, separate input letters,
a frontier $\#$ and an inactive symbol. Write $H_0$ for the start symbol
at home. A projection $B$ denotes running time. For a first-copy label
$A$ put
\[
 A_{t,i}=(U^tV^i)^* A(U^tV^i).
\]
Only the following local equations are imposed, at distance at most one.
A nonhalt home symbol implies $B$, by $(I-B)X_s=0$, and $[B,V]=0$.
For each legal running neighbourhood with current symbols $s_i$ and
prescribed next symbol $s'$ impose
\begin{equation}\label{eq:local}
 (I-(X_{s'})_{1,0})\,B\prod_{i\in J}(X_{s_i})_{0,i}=0
\end{equation}
with the product in increasing order. For an ordinary cell use the cell
and its two neighbours. The head, if present there, determines the
written symbol and the direction and state of a moving head. Without
a nearby head the tape is unchanged. At home use the cell and its right
neighbour. At the frontier use the cell and its left neighbour, treating
the frontier as a blank which may receive the head. A frontier on the
left alone forces the new frontier, with $J=\{-1\}$. The last rule
applies also at an inactive cell. No other update is needed at inactive
cells or for invalid neighbourhoods. With initial row
$H_0,a_n,\ldots,a_1,\#$ the forced interval at time $t$ runs from $0$
to $n+1+t$. The head stays strictly to the left of the frontier. Thus the
computation needs no initial condition on an infinite blank tape.

Include an origin projection $O_1$ and copy the family
$\{X_s,B,O_1\}$ as $\{X'_s,B',O_2\}$. For all labels $A,C$ of the
first family impose
\[
 [A,U']=[A,V']=[A',U]=[A',V]=[A,C']=0 .
\]
With a further projection $\Pi$ impose
\begin{align*}
 [\Pi,UU']=[\Pi,VV']&=[\Pi,A]=[\Pi,A']=0,\\
 (A-A')\Pi&=0,\qquad (I-\Pi)O=0,\qquad O=O_1O_2 .
\end{align*}
In the models constructed below $\Pi$ indicates that the two locations
coincide.

In this section write $\simeq$ for error bounded in $\st{\cdot}$ by
a fixed polynomial in $n$ times $\delta$. All coordinates and word
lengths used are polynomially bounded. For $x=(t,i)$ a simultaneous
translate by $(UU')^t(VV')^i$ agrees up to $\simeq$ with the individual
translate of either copy. Sorting the shifts and cancelling irrelevant
ones uses quadratically many swaps in the distance. Inverse swaps
follow by multiplying by inverses. By \eqref{eq:context} we obtain
\[
 [A_x,\Pi]\simeq[A'_x,\Pi]\simeq0,\qquad
 (A_x-A'_x)\Pi\simeq0,\qquad [A_x,C'_y]\simeq0.
\]
Consequently $[A_x,C_y]\Pi\simeq0$. Replace $C_y$ by its copy on $\Pi$,
commute the copy through $A_x$, move $\Pi$ past $A_x$ and restore
$C_y$. This works inside a list of translated labels ending in $\Pi$,
since $\Pi$ can be moved through the intervening suffix and back.
Conjugating \eqref{eq:local} and sorting shifts gives the corresponding
translated implication with polynomial error.

\topic{Propagation}
List the projections for the initial row at $(0,i)$, $0\le i\le n+1$,
in order as $T_1,\ldots,T_m$, $m=n+2$, and set
$F_w=T_m\cdots T_1\Pi$. Append projections for the true computation in
causal order. At each running time append the running bits out to the
next frontier and then the next row. Each running bit follows directly
from the nonhalt home symbol and $[B,V]=0$. Each other new projection
$T_l$ follows from at most four earlier ones whose ordered product
$A_l$ satisfies $(I-T_l)A_l\simeq0$. Put $F_l=T_l\cdots T_1\Pi$.
For $l>m$,
\[
                F_l-F_{l-1}=-(I-T_l)F_{l-1}\simeq0 .
\]
Indeed, reorder the earlier factors to put the antecedents at the left
in the prescribed order, then apply the implication once. Summing these
increments and using $T_l F_l=F_l$ gives
\begin{equation}\label{eq:prop}
                    (I-T_l)F_w\simeq0
\end{equation}
for every appended projection. For the initial ones just bring the
specified factor to the left.

Here is an explicit way to track the polynomial assertion. Let $N$ bound
the sum of the number of labels, all maximum distances, the command
count, test word lengths and $n+2$ for all prefixes of length at most $n$.
One may take $N$ polynomial and at least $2^{16}$. A translate has length
at most $8N+1$ and the products of filters below have length $O(N^3)$.
An elementary substitution in these contexts costs $O(N^3\delta)$.
Translating one relation uses $O(N^2)$ such substitutions. One swap on
$\Pi$ uses a bounded number of translated identities. Reordering a list
uses $O(N^2)$ swaps, each with $O(N)$ moves of $\Pi$. Finally
\eqref{eq:prop} sums at most $N$ increments of this cost. In particular
the error for a cell is never propagated recursively down all branches
of its dependence on earlier cells.

\subsection{Soundness on the initial filter}

Impose that each $G_i$ commutes with $U,V,\Pi$ and all $X_s$.
For the accumulator $J$, a unitary, impose on every nonhalt home symbol
\[
                  (U^*JU-W_s)X_s=0 ,
\]
where $W_s$ is $I$ for reset, $GJ$ for multiplication by a generator
or inverse $G$, and $J$ otherwise. At a sign check also impose
$(J-bI)X_s=0$. Set $Y=F_wD$. Translating in time and applying
\eqref{eq:prop} gives these updates on $Y$ for $J_t=U^{-t}JU^t$.
In a multiplication the translated $G$ can be replaced by $G$ since
it commutes with $U$ to the imposed accuracy. Starting after a reset,
sum the errors, each left multiplied by a unitary. Every test word $v$
therefore satisfies
\[
          \F{(v-bI)Y}\le e,\qquad \F{Y(v-bI)}\le e,\qquad
          \F{[w_i,Y]}\le e
\]
for a common $e=p_0(n)\delta$ with polynomial $p_0$. For the right
test and the commutators, pass each generator through the translated
initial labels and $\Pi$, then through $D$. This takes polynomially many
swaps. No commutation of a generator with a path step is imposed.

Suppose $Y\ne0$. Replace $w_i$ by the reflection
$A_i=\sgn(\re w_i)$, taking the sign at zero to be $1$. On the unit
circle $|z-\sgn(\re z)|\le |z^2-1|$. Spectral calculus and the square
tests bound both $\F{(A_i-w_i)Y}$ and $\F{Y(A_i-w_i)}$ by $e$. Thus
$\F{A_iY-YA_i}\le3e$. An ordered product of three reflections on $Y$
differs from $bY$ by at most $7e$. Move the rightmost remaining
reflection at each step to a right-acting word, at cost at most $2e$
each, then use the right test. In particular for a row $A,B_1,C$,
the orders $CAB_1$ and $CB_1A$ give
\[
       \F{(AB_1-bC)Y}\le 7e,\qquad \F{[A,B_1]Y}\le14e .
\]

Use the vectorization of $Y/\F Y$ as state, with Bob measuring transposed
reflections. Alice measures $A$ and then $B_1$ and reports $a,c,bac$
on the record $(a,c)$. If $P_a,Q_c$ are their spectral projections, the
unnormalized record is $Q_cP_aY$. Its discrepancy against Bob's first
sign is $\F{aQ_cP_aY-Q_cP_aYA}\le3e$. For his second sign move $B_1$
from the right through $Y$ and past $P_a$, at cost $3e+7e$. For the
third replace $YC$ by $CY$ and then by $bAB_1Y$, use $P_aA=aP_a$,
and commute $B_1$ through $P_a$ on $Y$. This costs at most $17e$.
The losing probability for a record is its squared discrepancy divided
by $4\F Y^2$, by the spectral projection for the opposite sign. Summing
the four records, every incidence has loss at most $(17e/\F Y)^2$.
The gap gives, also for $Y=0$,
\begin{equation}\label{eq:filter}
             w\notin\cL\quad\Longrightarrow\quad
             \F{F_wD}\le 17p_0(n)\delta/\sqrt g .
\end{equation}

\subsection{From the path to the filter}

For every $K=K_{ja}$ introduce a partial isometry $L=L_{ja}$, written
as a free unitary times a projection. Impose
\begin{align*}
 (I-X_{H_0})O&=0,\qquad (I-X_{\#})VZ=0,\qquad (I-X_a)VKO=0,\\
 LO&=VKO,\qquad (LV-VL)X_s=0\quad(s=H_0\text{ or an input letter}),\\
 (I-X_s)LX_s&=0\quad(s=\#\text{ or an input letter}).
\end{align*}
These equations push the previous input one cell to the right. In
particular the push is indexed by the new letter.

Put $A_w=F_w O$. All initial labels hold on $A_w$ to polynomial error
by \eqref{eq:context}. Also $(I-O)A_w\simeq0$. To see this, substitute
$O_1O_2$ for the left $O$ in $OF_w O$, pass $O_1$ through the list on
$\Pi$ and $O_2$ through it globally, commute both through $\Pi$, and
use $O_1O_2\simeq O$ and $O^2=O$. For $1\le i\le n+1$ we now have
\[
                 V^{i+1}K A_w\simeq V^i L A_w\simeq L V^i A_w .
\]
The first step uses $LO=VKO$. For the second, insert the known symbol at
positions $0,\ldots,i-1$ in turn and apply the restricted commutation.
None is the frontier. At position $i$ the letter or frontier is preserved
by $L$. This proves the inherited initial labels for $wa$ on $K A_w$.
The new letter follows from $(I-X_a)VKO=0$, and home, $\Pi$ and $O$
from $(I-O)K=0$ and the origin conditions. Telescoping the product of
contractions fixing this same argument gives
\[
                (I-A_{wa})K A_w\simeq0,\qquad A_{\varnothing}Z\simeq Z .
\]
Insert the filters in $S_n$ from the right, first at $Z$, then after each
step. At the next insertion the preceding filter is adjacent to that
step. Each insertion costs the preceding displayed bound plus the cost
in \eqref{eq:context} of the whole right suffix, of length $O(N^3)$.
There are only $n+1$ insertions. The resulting product is $F_w Q$ with
$Q$ a contractive word of polynomial length. Moving $D$ through $Q$
once gives
\[
                   \st{S_n}\le\F{F_wD}+p_1(n)\delta .
\]
This proves \eqref{eq:bad} by \eqref{eq:filter}. Applying the gap
directly to $S_nD$ would lack the commutators with the table generators.

\topic{Finite models}
At depth $n$ take a time cycle of all rows through the stopped row and
a space cycle of length $n+T(n)+4$, where $T(n)$ bounds the machine
runtime. Use two copies of this grid in Cartesian product, with the
level space as multiplicity at each pair of locations. The level itself
is the joint origin. Use the two pairs of cyclic shifts, label each copy
by the actual computation and leave exterior cells inactive. The running
bit is one except on the stopped row, so the cyclic return is free.
There is an unused predecessor of home. Let $O_1,O_2$ mark the respective
origins and $\Pi$ mark equal locations. The accepted input gives a
perfect table as above, constant throughout this product grid. At home
use the exact accumulator at every time, elsewhere any unitary.

Extend the step from its slice to the first copy's time-zero row with
the second copy at the origin. For each $0\le i\le n+1$ carry that
slice at position $i$ by the same isometry to position $i+1$ in the
next grid. This defines $L_{ja}$, zero off these slices and zero on the
last grid. Its specified source and target spaces have equal rank and
the images for a given $j,a$ are orthogonal, so the unitary extension
exists. The commutation with $V$ holds through the last input letter.
It is not tested on the frontier or the inactive predecessor of home.
On other rows or at other second locations both sides vanish. This
verifies the push equations except at the last transition.

The cost per level, including the level, is bounded by
\[
                    v(n)=\big[(T(n)+1)(n+T(n)+4)\big]^2 .
\]
A common multiple of the finitely many table dimensions suffices for
the level multiplicities, after replicating all slices together. Unused
space has identity shifts, inactive symbols, zero running, origin and
diagonal projections and zero partial maps. Complex solutions can be
made real by replacing each complex matrix by its real block
representation, which preserves multiplication and adjoints. This
finishes the proof of Lemma~\ref{lem:prefix}.\hfill$\square$

\section{A discounted path score}\label{sec:clock}

For each letter $a$ fix $q_a\in\{1,2\}$, a discount
$0<\lambda_a\le1/4$ and reward $0\le r_a\le1-\lambda_a$, all dyadic.
Take a PVM with outcomes $E_{ja}$ for $1\le j\le q_a$ and an unused
outcome $I-O$. With two unitaries $U_j$ independent of the tape shifts,
define
\begin{align}
 K_{ja}&=U_jE_{ja},\qquad P=\sum_{ja}r_a E_{ja},\notag\\
 \cA(X)&=\sum_{ja}\lambda_a K_{ja}^* X K_{ja},&
 \cA_*(Y)&=\sum_{ja}\lambda_a K_{ja}Y K_{ja}^* .\label{eq:maps}
\end{align}
The initial projections sum to $O$ and for each $j$ the ranges are
orthogonal. In particular
\[
         \sum K_{ja}^*K_{ja}=O,\qquad
         \sum K_{ja}K_{ja}^*\le2I .
\]
For a fixed integer $m$ take a PVM $(Z_i)_{i=1}^m$, a projection $Z$,
unitaries $V_i$ and equations $V_i Z V_i^*=Z_i$. Use the prefix test
with these steps and root $Z$.

The infinite series below serves only to analyse a finite construction.
Since $\op{\cA}\le1/4$ and $P+\cA(I)\le I$, we have
\begin{equation}\label{eq:formal}
 C_*=\sum_{l\ge0}\cA^l(P),\qquad 0\le C_*\le I,\qquad
 \cV=\sum_{i=1}^m\ph(V_i Z C_* Z V_i^*) .
\end{equation}
Indeed stack the $K_{ja}$ in a column, a contraction, and use the
block diagonal with entries $\lambda_a X$ between it and its adjoint.

Start with the matrix $ZV_i^*D$. Each step left multiplies the current
matrix by $K_{ja}$. Give a node the squared Frobenius norm of its
matrix. Its children have total weight at most that of the node, and
missing weight stops with zero further reward. Expanding the series
shows that $\cV$ is the sum over roots of the integrals of
\begin{equation}\label{eq:path}
                 \sum_{l\ge1}r_{a_l}\prod_{b<l}\lambda_{a_b}
\end{equation}
under these weights. Equivalently use finite truncations and pass to
the limit, since the tail after $l$ steps is at most $4^{-l}$ per unit
weight. The remaining reward at any step is at most one in local units.

\subsection{Two estimates for the state}

We need an error of order $\delta^2$ in expectations. A direct
approximation of the score to order $\delta$ would leave an error that
no fixed multiple of the squared residuals could absorb.

First, suppose $J=J^*$ is uniformly bounded with $\st J=O(\delta)$.
For any fixed polynomials $A,B$ with bounded coefficients,
\begin{equation}\label{eq:rotate}
 |\ph(AJB)-\ph(JBA)|
 \le\F{[D,A]}\big(\F{JBD}+\F{DJB}\big)=O(\delta^2).
\end{equation}
Expand $[D^2,A]=D[D,A]+[D,A]D$ and use Cauchy--Schwarz.
In the first norm commute $D$ through $B$ and in the second use
$\F{DJ}=\F{JD}$. This argument needs no small commutator for an
infinite series beyond the displayed assumptions on $J$.

\begin{lemma}[Compression]\label{lem:compress}
Let $E,W,Q$ be projections, $V$ unitary and $A=VEWEV^*$.
Suppose the matrices are bounded fixed expressions with commutator
errors $O(\delta)$, and
$\st{A-Q}+\st{[E,W]}=O(\delta)$. Then
$\ph(A)-\ph(Q)=O(\delta^2)$.
\end{lemma}
\begin{proof}
Write $X=A-Q$. We have $A-A^2=L^*L$ for
$L=(I-E)WEV^*$, with $\st L=O(\delta)$ by the commutator bound and
\eqref{eq:context}. Multiplication gives, with $Q'=I-Q$,
\[
  QXQ=-Q(X^2+L^*L)Q,\qquad Q'XQ'=Q'(X^2+L^*L)Q'.
\]
Their means are $O(\delta^2)$ since $\st{XQ},\st{LQ}$ and their
counterparts for $Q'$ are $O(\delta)$. Each off-diagonal mean is
$O(\delta^2)$ by \eqref{eq:rotate}, rotating the outer projection
past the state. Add the four terms.
\end{proof}

With $E=I$ this applies to two nearby projections. In particular the
total mass in \eqref{eq:path} is
\begin{equation}\label{eq:root}
              \sum_i\F{ZV_i^*D}^2
              =\sum_i\ph(Z_i)+O(\delta^2)=1+O(\delta^2).
\end{equation}

\section{Replacing the infinite score by a linear one}\label{sec:score}

Use two self-adjoint registers $C,H$, each a sum of twenty projections
minus $4I$. Introduce the residuals
\begin{equation}\label{eq:dual}
       R=C-P-\cA(C),\qquad S=H-Z-\cA_*(H).
\end{equation}
Their coefficients and all operator norm bounds are fixed.

\begin{lemma}[Cancellation]\label{lem:cancel}
There are further finite polynomial tests and a dyadic linear
combination $f$ of single projections and the identity such that
\[
                         \ph(f)=\cV+O(\delta^2).
\]
On the finite paths described below the added tests have vanishing
tracial error as the horizon tends to infinity.
\end{lemma}
\begin{proof}
Put $J=C-C_*$. Then $J=R+\cA(J)$. The stacked column bound gives
\begin{align*}
 \st{\cA(J)}
 &\le \tfrac14\Big(\sum_{ja}\F{JK_{ja}D}^2\Big)^{1/2}\\
 &\le \tfrac14\Big(\sum_{ja}\F{JDK_{ja}}^2\Big)^{1/2}+O(\delta)
 \le \tfrac{\sqrt2}{4}\st J+O(\delta).
\end{align*}
For the middle inequality use boundedness of $J$ and commute $D$
through the finitely many steps. The last inequality uses
$\sum K_{ja}K_{ja}^*\le2I$. Thus $\st J=O(\delta)$.

For each $i$, \eqref{eq:rotate} gives
\begin{align}
 \ph(V_i Z J Z V_i^*)&=\ph(JZ)+O(\delta^2)\notag\\
 &=\ph(JH)-\ph(J\cA_*(H))+O(\delta^2)\notag\\
 &=\ph(HJ)-\ph(H\cA(J))+O(\delta^2)
 =\ph(HR)+O(\delta^2).\label{eq:cancel}
\end{align}
Here $|\ph(JS)|\le\F{JD}\F{SD}$ since $J=J^*$.
For the third line rotate $HK_{ja}^*$ past $JK_{ja}$ in each term.
Consequently the expression to implement is
\begin{equation}\label{eq:finite}
        \sum_i\ph(V_i Z C Z V_i^*)-m\re\ph(HR).
\end{equation}
Omitting the second term would leave the linear contribution of $R$.

\topic{Products in the score}
For every projection summand $C_l$ of $C$ introduce projections $Q$
for the expressions
\[
             V_i Z C_l Z V_i^*,\qquad
             E_{ja} U_j^* C_l U_j E_{ja}.
\]
Treat the identity in the same way if needed. For each $A=VEWEV^*$
on this list impose $Q=A$ and $[E,W]=0$. For a step expression also
impose $[Q,H_b]=0$ for every projection summand $H_b$ of $H$.
The root replacement in \eqref{eq:finite} follows from
Lemma~\ref{lem:compress}. For the step replacement we claim
$\ph(H_b(A-Q))=O(\delta^2)$. In that lemma's proof the diagonal
terms now pair $XQH_bD$ with $XQD$ and $LQH_bD$ with $LQD$, and
likewise with $Q'$. Each factor has norm $O(\delta)$ by moving $D$
across the fixed suffix. For an off-diagonal term commute $H_b$ past
$Q$ in $\ph(H_bQXQ')$. The error is bounded by
$\F{[H_b,Q]^*D}\F{XQ'D}=O(\delta^2)$. Rotating the initial $Q$
past the state now gives zero up to $O(\delta^2)$ by
\eqref{eq:rotate} with left factor $QH_b$, since $Q'Q=0$.
The other term follows with $Q,Q'$ exchanged.

Only means of $H_bY$ remain nonlinear, where $Y$ is a projection
summand of $C,P$ or a step replacement $Q$. Impose $[H_b,Y]=0$ and
$N_{bY}=H_bYH_b$ with a new projection $N_{bY}$. The latter replaces
the compression to second order by Lemma~\ref{lem:compress}.
The omitted term $T=H_bY(I-H_b)=[H_b,Y](I-H_b)$ satisfies
$\st T+\st{T^*}=O(\delta)$ and $T=[H_b,T]$. Expanding
$[D^2,H_b]$ as in \eqref{eq:rotate} gives
$|\ph(T)|\le\F{[D,H_b]}(\F{TD}+\F{DT})=O(\delta^2)$.
These replacements define $f$. The residuals in \eqref{eq:dual}
still use the original expressions.
\end{proof}

\subsection{Realizing the registers}

We give the finite models promised in Lemma~\ref{lem:cancel}.
First, a rational scalar $z\in[0,1]$ on a space of dimension $r$
with $rz$ integral is a sum of twenty real projections minus $4I$.
For completeness, apply the spectral tetris construction
\cite[Table~1]{frame} to the constant row energy $4+z$.
Fill a row with unit coordinate columns as long as at least one unit
of energy remains. For a remainder $0<b<1$ use the two columns
\[
             \sqrt{b/2}\,e_j\ \pm\sqrt{1-b/2}\,e_{j+1}.
\]
The rows stay orthogonal and the next row receives $2-b$ units. The
last row has integral remaining energy by the total column count.
Each row meets at most nine columns, each column at most two rows.
Greedy colouring with twenty colours therefore ensures disjoint
supports within each colour. The sum of the rank-one projections of
each colour is a projection, and their total is $(4+z)I$.

Fix an infinite legal path $a_1,a_2,\ldots$ and retain levels
$0,\ldots,l-1$. Assume the following volume bound on $m$,
\[
        \rho_0=1,\quad \rho_n=\prod_{b=1}^n q_{a_b}^{-1},
        \qquad \sum_{n\ge0}\rho_n v(n)<m-2 .
\]
We will choose one $m$ for all encoded paths. Use level dimensions
$r_0\rho_n$ inside total dimension $mr_0$, with the root at level
zero. Choose $r_0$ divisible enough to make every slice integral and
accommodate all the table multiplicities for this finite horizon. Put
$E_{ja}$ on slice $j$ at each level with outgoing letter $a$, zero
elsewhere, and use the workspace of Lemma~\ref{lem:prefix}. For fixed
$j$ map each such slice onto the next level, and the final slice into
unused space. The prescribed images for this $j$ are orthogonal, hence
the maps extend to an orthogonal $U_j$. The $V_i$ may carry the root
onto any partition into $m$ equal ranks.

On level $n$ put $C=c_n I$, $H=h_n I$, where
\[
 c_l=0,\qquad c_n=r_{a_{n+1}}+\lambda_{a_{n+1}}c_{n+1},
 \qquad h_0=1,\qquad h_{n+1}=q_{a_{n+1}}\lambda_{a_{n+1}}h_n .
\]
Both registers are zero off the levels. These rational scalars lie in
$[0,1]$. The forward equation is exact and the dual equation can fail
only on images of last slices, of relative rank at most $\rho_{l-1}/m$.
The root score is the truncated sum \eqref{eq:path}.

For the projections realizing $C$ and $H$ use two separate tensor
factors with dimensions divisible by the respective denominators.
Tensor all previous maps with identities. Choose frame projections
blockwise on levels, using only the assigned factor. Off the levels
use four identity and sixteen zero projections. Each $C_l$ summand
commutes with the root and with every step range projection, since
a range is a sum of whole levels and possibly a subspace of the unused
part. Thus $E_{ja}$ commutes with $U_j^* C_l U_j$. The step compressions
act within their slices on the first extra factor, so commute with the
$H_b$ summands on the second. The $H_b$ also commute with $P$'s
summands and the $C_l$. All replacement projections can therefore be
taken exactly. Root conjugates need no commutations with $H_b$.
This proves the extension assertion whenever $\rho_n\to0$, as for all
paths used below.

\section{From equations to binary answers}\label{sec:bell}

We give the conversion with its error estimates since the rate of
approximation matters for an unconstrained value. A correlation is
\emph{synchronous} if equal questions always receive equal answers.
Write $m_x(p)$ for the average of Alice's and Bob's marginal
probabilities of answering one to $x$.

\begin{proposition}\label{prop:bell}
Suppose a finite list as in \eqref{eq:error} and a fixed dyadic linear
objective $f$ satisfy, for each parameter $t$ in a designated subset of
$[0,1]^d$,
\[
                 \ph(f)\le y(t)+C_0\delta^2
\]
with one constant, and real tracial assignments approach $y(t)$ with
$\delta\to0$. Allow parameter dependence only in separate linear
relations $A_i-t_i I=0$ with $A_i$ dyadic linear combinations of
projections and $I$. All other tests are fixed rational polynomials.
Then one fixed binary scenario has symmetric scores
\begin{equation}\label{eq:bell}
       F_t(p)=c(t)+B(p)+\sum_x b_x(t)m_x(p),
       \qquad \sup_p F_t(p)=y(t)
\end{equation}
on those parameters. Here $B$ is fixed, $b_x$ affine and $c$ of
degree at most two, with dyadic coefficients. Real projective
synchronous strategies on maximally entangled states approach the
supremum.
\end{proposition}

\subsection{Linear equations on projections}

First write each free unitary as a product of two free reflections.
Every real orthogonal matrix has this form by decomposing into lines
and rotation planes and factoring each plane rotation as two reflections.
This preserves the real lower models. On arbitrary assignments the
products are unitary and their commutator errors are bounded by the
sum for the two factors. Reflections have the form $2P-I$. Express each
original projection as $(I+X)/2$ in its associated reflection $X$.
Keep the original measurements.

We use the graph and triangle identities of Douglas and Mghirbi
\cite[\S4.2.1, (15)--(16)]{dm}, also used by Duman
\cite[Lemma~4]{duman}. Here they must control errors on the given
state while retaining the original projections in the objective.
In this subsection $\simeq$ means $O(\delta_{\rm lin})$ in the
state norm, with \eqref{eq:error} computed for the new linear system.
For fixed polynomials it respects products and adjoints by
\eqref{eq:context} and the commutator bounds.

Take a PVM $E_1,E_2,E_3$, called the axes. Require each $X$ to commute with them
by a joint measurement whose marginals agree with the two separate
measurements by linear equations. This works to the stated accuracy
because the joint marginals commute exactly. For each ordered $i\ne j$
and each required word $w$ in reflections, including subwords and the
empty word $1$, introduce $S_{ij}(w)$ as the difference of two outcomes
of a three-outcome PVM, their sum required to be $E_i+E_j$. Require
\[
                 \tfrac35(E_i-E_j)+\tfrac45 S_{ij}(w)
\]
to be such a difference with the same support by a new PVM and linear
equalities. Put $S=S_{ij}(w)$. Since $S$ is supported on the sum of its
two outcomes and squares to that sum, it is supported on $E_i+E_j$
up to $\simeq$. Squaring the second expression and using
$S^2\simeq E_i+E_j$ gives
$(E_i-E_j)S+S(E_i-E_j)\simeq0$. The diagonal blocks thus vanish up to
$\simeq$. For $U_{ji}(w)=E_jSE_i$ this gives
\[
               U_{ji}(w)^*U_{ji}(w)\simeq E_i,\qquad
               U_{ji}(w)U_{ji}(w)^*\simeq E_j .
\]

Identify $S_{ij}(1)=S_{ji}(1)$. Use a joint PVM for $X$ and the empty
word measurement with matching marginals. Set $S_{ij}(X)$ equal to
the linear combination of its joint outcomes with coefficients the
products of the two signs, taking zero on the unused outcome.
Thus $[X,S_{ij}(1)]\simeq0$ and $S_{ij}(X)\simeq X S_{ij}(1)$.
For each required product $vu=w$, including $1\cdot1=1$, and
distinct $i,j,k$, impose a linear equality to a fresh projection $T$,
\[
             T=\tfrac13\big(I+S_{ij}(u)+S_{jk}(v)+S_{ik}(w)\big).
\]
The $(k,i)$ block of $T^2=T$ gives
\[
             2U_{ki}(w)+U_{kj}(v)U_{ji}(u)\simeq3U_{ki}(w).
\]
It follows inductively that
$U_{ji}(w)\simeq E_j w U_{ji}(1)$. Indeed the empty corners commute
with each letter up to $\simeq$ and compose by the empty multiplication,
so the formula for $v,u$ implies that for $vu$.

For each fixed relation $\sum_w a_w w=0$ impose
$\sum_w a_w S_{ij}(w)=0$ for every pair. Take the $(j,i)$
corner and multiply on the right by $U_{ji}(1)^*$. Since the letters
commute with $E_j$ to the stated accuracy, this recovers
$E_j\sum_w a_w w\simeq0$. Sum over $j$, choosing any $i\ne j$ each
time. Leave the separate parameter equations unchanged. We have proved
$\delta^2\le C_1\delta_{\rm lin}^2$ for the recovered system.
Clear denominators in the fixed linear equations.

Conversely tensor with $I_3$ and put $w,w^*$ in the $(j,i),(i,j)$
corners of $S_{ij}(w)$, zero elsewhere. Such a signed operator and
its prescribed linear combination square to the plane support and
therefore have the required PVMs. The triangle is a projection by
block multiplication. The joint measurements exist by commutation.
Only the encoded original equations may have errors, controlled in
normalized trace by the old residuals and their adjoints. This proves
the linear reduction including the lower assertion.

\subsection{Repair and penalties}

Use a separate binary question for each outcome, and include the linear
row sums minus $I$ among the residuals. After dilation we may write the
state as $\operatorname{vec}(M)$, $\F M=1$, with $M$ rectangular.
Write $P_i$ for Alice's yes projections, $Q_i$ for the transposes of
Bob's, and $D=(MM^*)^{1/2}$. Define the scoreable quantities
\[
 \sigma=\sum_i\F{P_iM-MQ_i}^2,\qquad
 \zeta=\sum_{i\ne j\ {\rm in\ one\ row}}\F{P_i M Q_j}^2 .
\]
The first sums disagreements and the second forbidden joint yes
probabilities, with ordered pairs. We have
$\sum_i\F{[D,P_i]}^2\le 2\sigma$. Indeed take the commutator of
$\operatorname{diag}(P_i,Q_i)$ with
$\left(\begin{smallmatrix}0&M\\ M^*&0\end{smallmatrix}\right)$.
Taking the absolute value of the latter matrix can only decrease the
commutator norm, entrywise in its eigenbasis. Its new first block is $D$.

Let $L$ range over the linear residuals including row sums, and put
$e=\sigma+\zeta+\sum_L\st{L(P)}^2$. For distinct outcomes of a row,
\[
             \st{P_iP_j}=\F{P_iP_jM}
             \le\F{P_jM-MQ_j}+\F{P_i M Q_j}\le2\sqrt e .
\]
Repair each row in order. If the preceding corrected projections
$\widehat P_j$ are orthogonal and
$\st{\widehat P_j-P_j}=O(\sqrt e)$, they have commutator errors
$O(\sqrt e)$ by self-adjointness.
Let $T=I-\sum_{j<i}\widehat P_j$ in that row. Both $(I-T)P_i$ and
$P_i(I-T)$ have state norm $O(\sqrt e)$ by the pair estimates, moving
$D$ across $P_i$ for the first. Thus $U=TP_iT$ differs from $P_i$
by $O(\sqrt e)$ and $\st{U-U^2}=O(\sqrt e)$ by substitution.
Thresholding $U$ at $1/2$ gives a projection under $T$ within
$2\st{U-U^2}$ of $U$ in state norm by scalar functional calculus.
For the last outcome take the remaining projection, using the row sum.
This establishes the induction for the fixed finite list.

The repaired measurements have $\delta_{\rm lin}^2=O(e)$.
Lemma~\ref{lem:compress} for two projections gives an $O(e)$ change
in each marginal, since the old and repaired projections have commutator
errors $O(\sqrt e)$. Hence the raw Alice objective satisfies
$\ph(f(P))\le y(t)+C_2e$ with a uniform constant.

For $a_L=L(P)M$, $b_L=M L(Q)$ the cross term
$\re\langle a_L,b_L\rangle_{\rm F}$ is a linear combination of joint
probabilities, marginals and a constant. Moreover
\[
 2\re\langle a_L,b_L\rangle_{\rm F}
 =\F{a_L}^2+\F{b_L}^2-\F{a_L-b_L}^2
 \ge\st{L(P)}^2-c_L\sigma .
\]
Cauchy--Schwarz gives $c_L$ from the nonconstant coefficients alone.
From the raw objective subtract
\[
           2N\sum_L\re\langle a_L,b_L\rangle_{\rm F}+N\zeta+N'\sigma
\]
with integers $N>C_2$ and
$N'>C_2+N\sum_L c_L$. The score is bounded by $y(t)$.
On the tracial models take $M=I/\sqrt r$ and $P_i=Q_i$.
Then $\sigma=\zeta=0$ and the cross terms are the squared residuals.
Averaging the score with its player interchange preserves the upper
bound and the symmetric lower correlations. Only the cross terms for
$A_i-t_i I$ depend on $t$ and they expand exactly as in
\eqref{eq:bell}. This proves Proposition~\ref{prop:bell}.\hfill$\square$

\section{Programming the score}\label{sec:encode}

Fix $d\ge3$. A program word $w$ consists of a binary header spelling a
positive integer $h$, allowing leading zeros, followed by a delimiter,
then $h$ columns of $d$ bits. Write $k$ for the header length including
the delimiter. After the program come base-$256$ digits. The three
alphabets are disjoint. Fix a computable interpreter assigning a lower
enumeration of $x_w\in[0,1]$ to every complete program. This can always
be done by taking running maxima of the rationals printed, starting at
zero and clipping to $[0,1]$. The interpreter may use the entire finite
word as input. We specify it in Section~\ref{sec:coins}.

The language for Lemma~\ref{lem:prefix} accepts syntactically correct
prefixes through the end of the program, allowing any unfinished binary
header. After the program it accepts exactly strings $wz$ of the correct
form for which the base-$256$ fraction $[z]$ is zero or $[z]<x_w$.
This is a single computably enumerable language. It never needs a
test for equality to an unknown limit.

Use the following choices in \eqref{eq:maps}. For a header symbol write
$\gamma=2,4,6$ respectively for zero, one and the delimiter.
In a column write $b_i$ for its $i$th bit.
\begin{center}\small
\begin{tabular}{@{}lcccl@{}}
\toprule
Letter & Slices $q_a$ & Discount $\lambda_a$ & Reward $r_a$ & Register update $f_{ia}(X)$\\
\midrule
Header & 2 & $1/256$ & 0 & $8X-\gamma I$ for $i=3$, else $X$\\
Column & 1 & $1/4$ & 0 & $2X-b_iI$\\
Digit $b$ & 2 & $1/256$ & $b/256$ & $X$\\
\bottomrule
\end{tabular}
\end{center}

Use fresh registers $A_i$ given by sums of twenty projections minus
$4I$, and $X_i=(I+\re W_i)/2$ for new free unitaries $W_i$. Thus $0\le X_i\le I$
on every assignment. Add the equations
\begin{equation}\label{eq:shifts}
 A_i=t_iI,\qquad (X_i-A_i)Z=0,\qquad
 X_i K_{ja}=K_{ja} f_{ia}(X_i) .
\end{equation}
Only the first equations involve the parameters.

For the encodings put
\[
 J_h=\lceil\log(h+2)\rceil,\quad L_h=5J_h+8,\quad
 k=CJ_h+C',\quad \Delta_h=256^{-k}4^{-h},
\]
where $C,C'$ are fixed large positive integers. The interpreter and
language need no formula for $k$. We choose $C,C'$ after fixing the
polynomials in Lemma~\ref{lem:prefix}. For each stream let $B_i$ be
the integer represented by its $h$ bits, including leading zeros.
Require every run of equal bits in each stream to have length at most
$L_h$. Given arbitrary dyadic suffixes $\tau_i\in[1/8,7/8]$, set
\begin{equation}\label{eq:seeds}
 u_i=2^{-h}(B_i+\tau_i),\qquad
 t_i=u_i\ (i\ne3),\qquad
 t_3=\sum_{l=1}^k\gamma_l8^{-l}+8^{-k}u_3 .
\end{equation}
The run and suffix conditions restrict the encoding, with no need to
check them in the language. All parameters lie in the unit interval.

\begin{proposition}\label{prop:prog}
There is a fixed family \eqref{eq:bell} with
\[
                        \sup_p F_t(p)=\Delta_h x_w
\]
for every encoding \eqref{eq:seeds} above. The lower strategies can
be taken as in Proposition~\ref{prop:bell}.
\end{proposition}
\begin{proof}
Fix the true continuation to be the expansion of $x_w$ from below,
taking trailing $255$ in case of ambiguity, all zeros at zero and all
$255$ at one. Every truncation is accepted. A larger digit after a
matching prefix gives a positive fraction at least $x_w$, hence a
rejected word. After a smaller digit even an arbitrary continuation,
including phase changes, cannot overpay, by the bound of one on future
local reward.

Fix a root copy and a path of slice indices, and let
$Y_l=K_{j_la_l}\cdots K_{j_1a_1}ZV_i^*$, with $Y_0=ZV_i^*$.
Every fixed residual $R_0$ satisfies
$\st{R_0Y_l}=O((l+1)\delta)$ by \eqref{eq:context}. For a register
$X$ whose intended scalar is $u$ at this point the initial error
$\st{(X-tI)Y_0}$ is $O(\delta)$ by \eqref{eq:shifts}, moving $D$
through $ZV_i^*$ as necessary. For a step with affine update
$f(X)=aX-bI$ the new error about $au-b$ is at most
\begin{equation}\label{eq:rec}
                  a\,\st{(X-uI)Y_l}+O((l+1)\delta).
\end{equation}
This holds through the first wrong symbol using its own update.
If the predicted new scalar lies at distance $\xi>0$ from $[0,1]$,
the error bounds $\xi\st{Y_{l+1}}$ from below by spectral calculus.

\topic{Header}
A wrong header letter, including a change in the delimiter position,
changes its tag by at least two. The correct remainder is in $[0,1]$,
so $\xi\ge1$ for register three. At position $l$ the bound for the
wrong branch is $O(8^l\delta)$ by \eqref{eq:rec} and
$\sum_{j\ge1}j8^{-j}<\infty$. There are $2^l$ slice choices and at
most $|\Sigma|$ possible wrong letters. Every preceding reward is zero.
The total possible contribution is bounded by a constant times
\[
           \delta^2\sum_{l\ge1}256^{1-l}2^l8^{2l}=O(\delta^2).
\]
A nonheader letter before the delimiter violates the syntax, so
\eqref{eq:bad} gives the same conclusion with $p(l)+O(1)$ in place of
$8^l$. The extra constant pays for moving $D$ past $V_i^*$.

\topic{Columns}
On entry to the body every register error is $O(8^k\delta)$, also
for those updated by the identity since $O(k^2)\le O(8^k)$. At
column $j$ the bound through a wrong bit is $O(8^k2^j\delta)$ by
\eqref{eq:rec}, using $\sum_{r\ge1}(k+r)2^{-r}=O(k+1)$.
The correct remainder after any bit lies in
$[2^{-L_h-3},1-2^{-L_h-3}]$. Indeed a run of at most $L_h$ bits
is followed either by the opposite bit or by a suffix separated from
both endpoints by $1/8$. This includes the final bit. A wrong bit
shifts this remainder by one in absolute value, so
$\xi\ge2^{-L_h-3}$ in the differing coordinate. There are only
$2^k$ slice paths throughout the body. With the preceding discounts
the total possible charge is
\[
       O\left(\delta^2\sum_{j=1}^h
       2^k256^{-k}4^{1-j}\,8^{2k}4^j 2^{2L_h}\right)
       =O\left(h\,2^{2L_h-k}\delta^2\right).
\]
This is uniformly bounded by $O(\delta^2)$ for $C$ large enough.
At a first unexpected phase the language rejects the word. Its last
step can at most double the path count, and \eqref{eq:bad} bounds
the total of these terms by
$O(2^k256^{-k}\operatorname{poly}(k+h)\delta^2)$.

\topic{Data}
At digit $j$ it suffices to count the first larger digit and the first
phase violation after a correct prefix. There are at most $|\Sigma|$
such words, all rejected, and at most $2^{k+j}$ slice choices for each.
The excess per unit weight is at most $\Delta_h256^{1-j}$. Hence the
bound is a constant times
\[
       \delta^2\,2^k\Delta_h\sum_{j\ge1}2^j256^{1-j}
                      (1+p(k+h+j))^2=O(\delta^2).
\]
Before every charged deviation the prefix is uniquely determined
apart from slice indices. Stopping cannot increase the reward. By
\eqref{eq:root}, summing over the fixed number of root copies gives
$\cV\le \Delta_h x_w+O(\delta^2)$.

\topic{One root size for all words}
The volume in root units is bounded by
\[
 \sum_{n\ge0}2^{-n}v(n)
 +2^{-k}\left(\sum_{j=0}^{h-1}v(k+j)
                   +\sum_{j\ge0}2^{-j}v(k+h+j)\right).
\]
The parenthesis is polynomially bounded in $k+h$. The analogous
polynomial in the phase estimate above is fixed as well. Since $k$
grows as $C\log h+O(1)$, a single sufficiently large $C$ bounds both
costs, and $C'$ can ensure enough header positions. Fix an integer
$m$ exceeding the resulting volume bound by more than two.
Changing $C,C'$ does not change the machine printing the prefix tests.

Use the finite models from Sections~\ref{sec:prefix}--\ref{sec:score}
along the true continuation, truncating within the data. Put the
correct successive remainders on levels as $X_i$, keeping the suffixes
constant on data levels. Any assigned scalar $z\in[0,1]$ is realized by
a real plane rotation with cosine $2z-1$ after doubling. Realize $A_i$
as $t_iI$ on the whole space by the frame construction. The last-level
defects tend to zero since data steps halve the dimensions at each
step. The score tends to $\Delta_h x_w$. Lemma~\ref{lem:cancel} and
Proposition~\ref{prop:bell} finish the proof.
\end{proof}

\section{A deterministic predicate for the signed score}\label{sec:table}

We put all dependence on $t$ into the question probabilities. In this
section an identity game means a game with exactly one winning answer
pair at each question pair, in the terminology of Czekaj et al.\
\cite{idgame}. The final predicate will also have some questions on
which the answers are irrelevant.

\begin{lemma}\label{lem:table}
For a family as in Proposition~\ref{prop:bell}, there is one symmetric
binary identity game with independent questions of the same affine law
$\nu_t$, strictly positive throughout $[0,1]^d$, whose value on the
designated parameters is
\[
                       A(t)+\beta\sup_p F_t(p).
\]
The law and the polynomial $A$ of degree at most two have dyadic
coefficients, and $\beta$ is a fixed positive power of $1/2$.
\end{lemma}

\begin{proof}
Pad the base question set to size $n\ge2$ a power of two. Put
$d_x=p(0,1\mid x,x)+p(1,0\mid x,x)$. Write the fixed part as
\[
 B(p)=c_*+\sum_{x\ne y,a,b}g_{xyab}p(a,b\mid x,y)-\sum_x h_xd_x,
 \quad g_{xyab}=g_{yxba},\quad \sum_{a,b}g_{xyab}=0 .
\]
Indeed a symmetric diagonal table is spanned by the constant, the
sum of the yes indicators and the disagreement indicator. Move each
marginal to any other question on the opposite side and its swapped
term to the reverse pair, by no-signalling. Subtract each off-diagonal
table's mean, adding it to the constant. All operations preserve
dyadic coefficients.

For now use uniform base questions. For $x\ne y$ prescribe frequencies
$1/4+n^2\lambda g_{xyab}$ of winning pairs $(a,b)$, with the reversed
frequencies transposed. On $x=y$ use $00,11$ equally. Choose $\lambda$
a sufficiently small positive power of $1/2$ so off-diagonal frequencies
are positive and $|n^2\lambda h_x|\le1/4$. We will also require one
further smallness condition below.

\topic{Balancing the tags}
Give each base question a uniform tag in $\ZZ/M\ZZ$. For $x\le y$
colour the possible sums of the two tags by answer pairs in the
prescribed frequencies. Use this colour as the winning pair and
transpose for $x>y$. The diagonal colours are symmetric.
We can choose $M$ a power of two and each colouring so that every
centred colour matrix on pairs of tags, divided by $M$, has operator
norm at most $1/(16n)$.

Indeed choose independent colours on residues according to the desired
law. For a fixed colour of frequency $p$ let $f$ be its indicator
minus $p$. Each normalized Fourier coefficient
$M^{-1}\sum_z f(z)\exp(2\pi i jz/M)$ has fourth absolute moment
$O(M^{-2})$. In the expansion a term with a singleton index vanishes,
leaving $O(M^2)$ terms before normalization. Markov's inequality and
a union bound over all $M$ frequencies and the fixed number of colours
and pairs give positive probability that all moduli are below $1/(160n)$
for large $M$. Include frequency zero and choose $M$ clearing the
denominators. Recolouring at most $4M/(160n)$ residues to fix the
counts changes any coefficient by at most $4/(160n)$. The matrix
$M^{-1}f(u+v)$ sends a Fourier basis vector to the opposite frequency
times the corresponding coefficient, proving the claim.

Average any strategy over its own tags on each side to obtain $\bar p$,
a valid base correlation. With projective measurements on a pure state
write $U_{xu},V_{yv}$ for the vectors obtained by applying the respective
yes projections to the state. Let $v_x,w_y$ be their mean squared
deviations from the tag means. Then
\[
 d_x(\bar p)=v_x+w_x+\|\overline U_x-\overline V_x\|^2 .
\]
The no vectors have the same variances, since they are the original
state minus the yes vectors. Every centred colour matrix has zero row
and column sums. Thus only centred vectors contribute to the discrepancy
between the deterministic score and the prescribed frequency average.
The matrix norm bound applies coordinatewise to vector-valued functions.
Summing the four colours bounds the discrepancy by
\[
        \frac{4}{16n^3}\sum_{x,y}\sqrt{v_xw_y}
            \le \frac1{8n^2}\sum_x(v_x+w_x).
\]
The prescribed average itself equals
\[
 D_0+\lambda(B(\bar p)-c_*)
       -\sum_x\left(\frac1{2n^2}-\lambda h_x\right)d_x(\bar p),
 \qquad D_0=\frac{n(n-1)/4+n/2}{n^2}.
\]
The diagonal loss absorbs the discrepancy. The upper bound
$D_0+\lambda(B(\bar p)-c_*)$ is attained for synchronous strategies
which ignore tags, at their own value of $B$.

\topic{Implementing the marginal terms}
Give the preceding questions total mass $q=1/2$. For each $x$ add
two auxiliary names $(x,1),(x,0)$ with masses respectively
\[
      g_0+e_x,\quad g_0-e_x,\qquad
      g_0=\frac1{4n},\quad e_x=\frac{qn\lambda}{4}b_x(t).
\]
Choose $\lambda$ small enough from the start that $|e_x|<g_0$ throughout
the cube. Each auxiliary name also has a fair bit. Its required answer
is always zero. Against this name a base question must output the named
bit if the base names match, and the fair bit otherwise. On two
auxiliary questions only $00$ wins. Answering zero on every auxiliary
question cannot decrease the score, since it retains all previously
winning events by no-signalling.

The two-auxiliary contribution is $(1-q)^2$. Unmatched mixed pairs
give $q(1-q)(1-1/n)$ by the independent fair bit. Matched pairs give
\[
 \frac{2q}{n}\sum_x\big((g_0-e_x)(1-m_x)+(g_0+e_x)m_x\big)
 =\frac{2q}{n}\sum_x(g_0-e_x)+q^2\lambda\sum_x b_x(t)m_x ,
\]
where the marginals are those of $\bar p$. Combining with the
base-base score, take $\beta=q^2\lambda$ and
\begin{align*}
 A(t)={}&q^2(D_0-\lambda c_*)+(1-q)^2+q(1-q)(1-1/n)\\
        &+\frac{2q}{n}\sum_x(g_0-e_x)-\beta c(t).
\end{align*}
The upper bound follows for all strategies. The synchronous lower
sequence ignoring tags, with zero auxiliary answers, gives equality in
the limit. All masses are positive affine functions with dyadic
coefficients.
\end{proof}

\section{Recovering the target with three biases}\label{sec:coins}

Write $u=t_1$, $v=t_2$, $a=(u+v)/2$. The first two streams will
serve two purposes. Their sum sets the coarse value. Their individual
bits, together with the other streams, describe how much is still
missing.

\subsection{A sampler with no hidden verifier randomness}

For a small positive power $c$ of $1/2$, use three types of questions
with total masses
\begin{equation}\label{eq:masses}
           s=ca(1-a),\qquad r=a-s^2A(t),\qquad 1-s-r .
\end{equation}
On the first type, called active, use the conditional law $\nu_t$
of Lemma~\ref{lem:table}. The other two types are good and bad,
each with a fair tag. Two active questions play that lemma's game.
With exactly one passive question accept if it is good and its tag
is one. On two passive questions accept for two good, reject for two
bad and for one of each accept when their tags agree. All these
passive rules ignore answers. Their total contribution is
$sr+r^2+r(1-s-r)=r$. Hence on encoded inputs the value is exactly
\begin{equation}\label{eq:target}
                  a+s^2\beta\Delta_h x_w .
\end{equation}
The coefficient of $x_w$ depends on the first two parameters only
through their sum for fixed lengths.

We verify that these laws come from a fixed number of tosses. The
three masses factor as
\[
 ca(1-a),\qquad a[1-c^2a(1-a)^2A(t)],\qquad
 (1-a)[1-ca+c^2a^2(1-a)A(t)] .
\]
For each bracket expand in products
$\prod_i t_i^{j_i}(1-t_i)^{D-j_i}$ at a fixed sufficiently large
degree $D$ in each variable. Multiply each monomial by appropriate
powers of $t_i+(1-t_i)$ to reach that degree. At $c=0$ the coefficients
are products of binomial coefficients, all strictly positive. Thus for
one sufficiently small dyadic $c$ they stay positive. The factors
$a,1-a$ have nonnegative such expansions. Multiplication and raising
degrees preserve nonnegativity and dyadic coefficients. In particular
all three masses are positive for $0<a<1$.

At a common degree the three coefficients at a multi-index $j$ sum
to $\prod_i\binom D{j_i}$, by uniqueness of expansion of the constant
one. For uniqueness divide by $\prod_i(1-t_i)^D$ in the open cube
and use independence of monomials in $t_i/(1-t_i)$. The sum is
precisely the number of ordered toss strings with those counts. Divide
the three nonnegative dyadic totals among these strings of unit
capacity, filling them in order. The conditional split on each string
is dyadic and can use a common finite number of fair bits. Finally
$\nu_t$ is affine, so one fresh toss of each coin selects a vertex
whose dyadic law, averaged over those vertices, is exactly $\nu_t$.
Unused tosses can be discarded. This realizes the sampler and confirms
that the predicate itself is deterministic.

\subsection{Choosing the first two streams}

Fix $0<\alpha<1$ with lower name of length $n$. For large $h$ put
\begin{equation}\label{eq:grid}
        R=2h+8k+J_h,\qquad a=2^{-R}\lfloor 2^R\alpha\rfloor .
\end{equation}
Since $a\to\alpha$, eventually $0<a<1$ and
$2^{-R}=\Delta_h2^{-J_h}\le s^2\beta\Delta_h$. We want the
interpreter to enumerate
\begin{equation}\label{eq:remainder}
         x_w=\clip\left(\frac{\alpha-a}{s^2\beta\Delta_h}\right),
         \qquad \clip(x)=\min(1,\max(0,x)).
\end{equation}
This is effective from a lower name once the finite data in the
formula are known. The integer in \eqref{eq:grid} is our nonuniform
choice.

Choose $\tau_1$ from $1/4,1/2,3/4$ so that
$\tau_2=\{2^{h+1}a-\tau_1\}$ lies in $[1/8,7/8]$. The three options
are separated by at least $1/4$ on the circle, so at most one falls in
the excluded open arc. Put $M=\lfloor 2^{h+1}a-\tau_1\rfloor$.
We require
\[
             B_1+B_2=M,\qquad
             a=2^{-h-1}(B_1+B_2+\tau_1+\tau_2).
\]
The second equality then holds automatically. The suffixes together
cost $R-h+O(1)$ bits to specify, since $\tau_2$ is a multiple of
$2^{-(R-h-1)}$ for large $h$. Set all other suffixes to $1/2$.

\begin{lemma}\label{lem:store}
For sufficiently large $h$ the streams with this prescribed sum
can carry $(d-1)h-O_d(\log h)$ arbitrary bits, recoverable from the
$h$ columns alone, while obeying the run bound $L_h$. The threshold
is uniform on each fixed compact interior interval.
\end{lemma}
\begin{proof}
Fix the first $J_h$ bits of $B_1$ to those of $a$ after the binary
point, taking the terminating expansion. Whatever the remaining bits,
\[
  |2^{-h}B_1-a|\le2^{-J_h},\qquad
  |2^{-h}(M-B_1)-a|\le2^{-J_h}+2^{1-h}.
\]
Thus $B_2=M-B_1$ is an $h$-bit integer for all sufficiently large
$h$, allowing leading zeros.

Put $\ell=4J_h+8$. In the remaining $h-J_h$ positions of $B_1$
prescribe, for every position after the first $\ell$ of them, the
exclusive-or of its bit with the bit $\ell$ places earlier. This
stores $h-J_h-\ell$ bits. Choose the initial $\ell$ bits in that
segment uniformly. Every consecutive block of $\ell$ bits within the
segment is uniform, since each position is a different initial bit
up to a prescribed flip. A particular block of $B_2$ is the
corresponding block of $M$ minus that of $B_1$ and an incoming
borrow of zero or one, modulo $2^\ell$. Even if the borrow depends on
the block, at most four block values of $B_1$ can give a constant
block of $B_2$. Two values give a constant block of $B_1$.
The union bound $6h2^{-\ell}<1$ supplies a choice avoiding all such
blocks. Even with the initial $J_h$ uncontrolled positions the run
length is at most $J_h+\ell=L_h$.

For every stream numbered $3$ through $d$ use the same exclusive-or
rule on all $h$ positions, storing $h-\ell$ bits each. The bound
$2h2^{-\ell}<1$ works separately for each. The stored bits can
be read without knowing any of the choices or $M$.
Their number is $(d-1)(h-\ell)-J_h$.
\end{proof}

\subsection{Decoding and the order of choices}

Here is one fixed interpreter for each $d$. Read the differences of
Lemma~\ref{lem:store} in order, first from stream one, then from streams
three through $d$. The program knows $k,h$ by parsing the header and
can therefore compute $R$ in \eqref{eq:grid}. Use a mode bit followed
by a self-delimiting binary program and, in the second mode, two
self-delimiting nonnegative integers and the two suffix fields just
described. The three choices of $\tau_1$ use two bits and $\tau_2$
uses $R-h-1$ bits. Ignore padding. For example encode a string length
plus one by the length of its binary representation in unary, a
separator and that representation, then append the string. The
overhead for an $n$-bit program is $O(\log(n+2))$.

In the first mode just simulate the program. In the second, interpret
the two integers as exponents specifying $c,\beta$ as inverse powers
of two. Read $B_1,B_2$ directly from the columns. Recover $a$ from
their sum and the suffix fields, compute $s=ca(1-a)$, and apply
\eqref{eq:remainder} to running lower approximants from the program.
Invalid fields or a zero denominator may give zero. This procedure
only reads finite strings and enumerates rationals. In particular
it contains neither the chosen exponents nor any bound on the size
of its own prefix test.

Fix this interpreter first, then the prefix polynomials, header
constants and root size, then the penalties, table and sampler.
Only now place the resulting two exponents in the data. Their cost
is a constant independent of $h,n$. The total space required is
\[
       n+R-h+O_d(\log(n+2)+1)
             =n+h+O_d(\log(h+n+2)).
\]
By Lemma~\ref{lem:store} it fits eventually for each $d\ge3$.
The fields depending on $a$ are chosen before encoding any differences.
The decoder uses the bits of $B_1,B_2$ already present, so their
integer sum need not be stored again.

For the choice \eqref{eq:grid} the clipping in \eqref{eq:remainder}
preserves the quotient. Substitution into \eqref{eq:target} gives
precisely $\alpha$. Setting $u=v=0$ or $u=v=1$ gives only bad or only
good questions, respectively. On passive questions the players may
use the same constant answer. The active lower strategies already
have real projective measurements and agree on equal questions.
This proves Theorem~\ref{thm:main} by taking $d=3$.

For Theorem~\ref{thm:list}, on $[\eta,1-\eta]$ choose
$h=\lceil n/(d-2)\rceil+M_0\lceil\log(n+2)\rceil+M_1$
with fixed positive integers $M_0,M_1$ large enough for
the space bound and the uniform interior estimates. This is possible
since the surplus is $(d-2)h-n-O_d(\log(h+n+2))$ and $s$ stays
bounded below once $a\ge\eta/2$ and $a\le1-\eta/2$. Take $R(n)=R$ in
\eqref{eq:grid}, so $R=2h+O_d(\log(h+2))$.

At an arbitrary $R$-bit index $j$, use $a=j2^{-R}$ and try the three
suffix choices, then the initial blocks in Lemma~\ref{lem:store}.
Check the integer ranges and run bounds and output the first valid
encoding. Use the all-zero vector on failure. At the correct index
the preceding construction guarantees success. At most
$3\cdot 2^{(d-1)\ell}$ choices need testing, polynomial in $n+2$ since
$\ell=4J_h+8$ and $d$ is fixed. Forming the fields, testing each
choice and writing the biases use only polynomially many operations
on $O_{d,\eta}(n+1)$-bit strings. The algorithm copies the program
into the fields without running it. This proves the indexed and list
claims.\hfill$\square$

\section{Signed scores and a noncomputable value}

\begin{corollary}\label{cor:signed}
On a single fixed binary scenario the suprema of rational Bell
functionals are exactly the finite left-c.e.\ reals. A functional
with prescribed supremum in $[0,1]$ can be computed from a lower name.
\end{corollary}
\begin{proof}
Use the first mode and run the encoding of Lemma~\ref{lem:store} with
the auxiliary coarse value $a=1/2$, independently of the target.
Take $\tau_1=\tau_2=1/2$ and $M=2^h-1$. Every sufficiently large
$h$ has enough capacity, and the initial blocks can be found by
finite search. Divide \eqref{eq:bell} by the known $\Delta_h$.
Thus rational Bell suprema on one fixed binary scenario include
every left-c.e.\ real in $[0,1]$ uniformly from lower names. Rational
translation and positive scaling give every finite left-c.e.\ real,
uniformly with supplied rational range bounds. The converse is the
enumeration argument of Section~\ref{sec:intro}.
\end{proof}

\topic{Degrees in the fixed family}
Proposition~10.1 of \cite{values} realizes all computably enumerable
degrees for varying game tables. To see how this follows here within
one fixed family, for a computably enumerable set $E$ of nonnegative integers, consider
\[
                        \alpha_E=\sum_{i\in E}2\cdot4^{-i-1}.
\]
Enumerating distinct members gives a lower name. Membership queries to
$E$ give arbitrary accuracy by the geometric tail bound. Conversely,
once the terms through $i-1$ have been subtracted, the remainder is
at most $\tfrac23\,4^{-i-1}$ if $i\notin E$ and at least
$2\cdot4^{-i-1}$ otherwise. Comparison with the midpoint therefore
recovers membership successively from approximations to $\alpha_E$.
Theorem~\ref{thm:main} gives three biases for which the entangled value
has this same Turing degree.
In particular take $E$ to be the halting set. A related separated
expansion occurs in \cite[p.~2]{duman} for constrained optima.

This last value cannot be attained in finite dimension. Otherwise after
dilation it would be the optimum in some fixed pair of dimensions for
projective strategies. The unit state and projection conditions are
closed polynomial constraints in a bounded box of real and imaginary
entries. A rational threshold strictly above the maximum can be
recognized by adding the inequality requiring at least that score
and subdividing the box. Discard each subbox where interval evaluation
contradicts a constraint. If boxes survive arbitrarily fine uniform
subdivisions, a limit point of their centres satisfies every
constraint, since the interval widths for fixed polynomials tend
uniformly to zero. Thus strict upper bounds are enumerable. Together
with the fixed-dimension enumeration of projective strategies in
Section~\ref{sec:intro} this gives a computable optimum.

\noindent{\footnotesize\textbf{Provenance.}
OpenAI Codex developed the argument and wrote this manuscript and the
verification code under Mack Grenfell's direction. AI checks covered the
derivations and cited statements. The gap theorem is used as an external
result. The checks do not constitute a formal proof of the main theorems.
There has been no human mathematical review or peer review.\par}
\end{document}